\documentclass[11pt,reqno]{amsart}

\usepackage[margin=1in,headheight=14pt,heightrounded]{geometry}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{hyperref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue
}

\renewcommand{\det}{\operatorname{det}}
\DeclareMathOperator{\perm}{perm}
\DeclareMathOperator{\per}{per}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\Spec}{Spec}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\title[A Sharp Joint Carlen--Lieb--Loss Inequality]{A Sharp Joint Carlen--Lieb--Loss Inequality for the Permanent and Determinant of Complex Matrices}

\author{Rongyu Xu}
\address{Johns Hopkins University, Baltimore, MD 21218, USA}
\email{rxu37@jh.edu}

\date{20 December 2026}


\begin{document}

\begin{abstract}
Let $X \in \mathbb{C}^{n \times n}$ have rows $R_1,\dots,R_n \in \mathbb{C}^n$, and set $C_n := (n!)^2 / n^n$. Carlen, Lieb, and Loss proved the sharp permanent analogue $|\operatorname{perm}_n(X)|^2 \le C_n \prod_{i=1}^n \|R_i\|_2^2$ of Hadamard's determinant inequality $|\det_n(X)|^2 \le \prod_{i=1}^n \|R_i\|_2^2$, whose nonzero-row extremizers for $n \ge 3$ are geometrically antipodal: rank-one matrices with constant-modulus rows versus matrices with mutually orthogonal rows (unitary after row normalization). We prove the sharp all-order complex affine joint inequality
\[
|\operatorname{perm}_n(X)|^2 + (C_n - 1)|\det_n(X)|^2 \;\le\; C_n \prod_{i=1}^n \|R_i\|_2^2
\]
for every $n \ge 2$ and every $X \in \mathbb{C}^{n \times n}$, where both constants are simultaneously sharp, yielding $\max_{\|R_i\|_2=1}(|\operatorname{perm}_n(X)|^2 + t|\det_n(X)|^2) = \max\{C_n, 1 + t\}$ for all $t \in \mathbb{R}$, and classify all equality cases for $n \ge 3$ (a zero row, a monomial matrix, or a rank-one matrix with nonzero constant-modulus rows; for $n = 2$ we record the exact remainder identity). The proof combines a squarefree raising--lowering commutation identity with an equicorrelation determinant bound and a root-mean-square symmetrization bound for permanents of nonnegative symmetric matrices. The same commutation identity yields explicit mixed Hermitian (and hence real) sum-of-squares identities for the ordinary Carlen--Lieb--Loss inequality and a partial joint bound (sharp at $n = 3$), complemented by compact exact certificates at $n = 3$ (complex) and $n = 4$ (real).
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}

For an $n \times n$ complex matrix $X = (x_{i,j})_{1 \le i,j \le n} \in \mathbb{C}^{n \times n}$ with rows $R_1,\dots,R_n \in \mathbb{C}^n$ and Euclidean norms $\|R_i\|_2 := (\sum_{j=1}^n |x_{i,j}|^2)^{1/2}$, Hadamard's classical inequality~\cite{Hadamard1893} states that
\begin{equation}
\label{eq:hadamard}
|\det_n(X)|^2 \;\le\; \prod_{i=1}^n \|R_i\|_2^2,
\end{equation}
with equality (for nonzero rows) if and only if the rows $R_1,\dots,R_n$ are mutually orthogonal. More than a century later, Carlen, Lieb, and Loss~\cite{CarlenLiebLoss2006} established the sharp permanent analogue:
\begin{equation}
\label{eq:cll}
|\perm_n(X)|^2 \;\le\; C_n \prod_{i=1}^n \|R_i\|_2^2,
\qquad
C_n \;:=\; \frac{(n!)^2}{n^n},
\end{equation}
showing that for $n \ge 3$ equality holds if and only if $X$ has a zero row or $X$ has rank $1$ and every entry of each row has the same modulus (see~\cite[Theorem~1.1]{CarlenLiebLoss2006}, stated equivalently for columns).

Observe that for $n \ge 3$ and matrices with no zero row, the extremizers of~\eqref{eq:hadamard} and~\eqref{eq:cll} are geometrically antipodal. Equality in~\eqref{eq:cll} forces $\rk(X) = 1$, so $\det_n(X) = 0$ (whereas at $n = 2$, $C_2 = 1$ and $I_2$ attains equality in both inequalities simultaneously). Conversely, for $n \ge 3$ and nonzero rows, equality in~\eqref{eq:hadamard} forces $X$ (after row normalization) to be unitary, on which $|\perm_n(X)|^2 \le 1$ by the Marcus--Newman inequality~\cite{MarcusNewman1962} rather than the super-exponential ceiling $C_n \sim 2\pi n (n/e^2)^n$. Two natural questions arise immediately from this geometric opposition:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
\item What is the sharp affine simultaneous trade-off between $|\perm_n(X)|^2$ and $|\det_n(X)|^2$ relative to $\prod_{i=1}^n \|R_i\|_2^2$ over all $X \in \mathbb{C}^{n \times n}$, and what is its exact equality locus?
\item Carlen, Lieb, and Loss proved~\eqref{eq:cll} both via multilinear interpolation and via an elementary AM--GM induction~\cite[\S3]{CarlenLiebLoss2006}; can~\eqref{eq:cll}---and its sharp joint strengthening---be certified purely algebraically as an explicit polynomial sum of squares (SOS) in the entries of $X$ and $\overline{X}$?
\end{enumerate}

This paper resolves the sharp affine trade-off Question~(1) completely for all $n \ge 2$ (noting that for $n \ge 3$ and fixed $0 < d < 1$ under unit row norms, our equality classification implies strict inequality beneath the affine envelope, leaving the nonlinear Pareto curve $\max_{\|R_i\|_2=1,\, |\det_n(X)|^2 = d} |\perm_n(X)|^2$ open), gives an explicit polynomial SOS certification of~\eqref{eq:cll} for all $n \ge 2$, and establishes both an all-order partial joint SOS identity (already sharp at $n=3$) and an exact rational sharp joint SOS certificate at $n = 4$ over $\mathbb{R}$. Throughout, we write $\perm_n(X)$ for the permanent of an arbitrary complex square matrix (or square submatrix) and $\per(G)$ for the permanent of a Hermitian or nonnegative symmetric matrix.

\subsection{Main results}

Our main theorem gives the exact affine joint strengthening of~\eqref{eq:hadamard} and~\eqref{eq:cll} over $\mathbb{C}^{n \times n}$ together with its complete equality classification.

\begin{theorem}[Sharp complex joint Carlen--Lieb--Loss inequality and equality classification]
\label{thm:joint-cll}
For every integer $n \ge 2$ and every complex matrix $X \in \mathbb{C}^{n \times n}$ with rows $R_1,\dots,R_n$, let $C_n := (n!)^2 / n^n$. Then
\begin{equation}
\label{eq:joint-cll}
|\perm_n(X)|^2 + (C_n - 1)|\det_n(X)|^2 \;\le\; C_n \prod_{i=1}^n \|R_i\|_2^2.
\end{equation}
Both constants in~\eqref{eq:joint-cll} are simultaneously sharp: $C_n$ cannot be decreased (attained at the all-ones matrix $J_n$), and for fixed $C_n$ the coefficient $C_n - 1$ cannot be increased (attained at the identity matrix $I_n$). Moreover:
\begin{enumerate}[label=(\alph*), leftmargin=2em]
\item For $n = 2$ (where $C_2 = 1$), the defect satisfies the exact identity
\begin{equation}
\label{eq:n2-exact}
\|R_1\|_2^2 \|R_2\|_2^2 - |\perm_2(X)|^2 \;=\; |x_{1,1}\overline{x}_{2,1} - x_{1,2}\overline{x}_{2,2}|^2,
\end{equation}
so equality holds if and only if $x_{1,1}\overline{x}_{2,1} = x_{1,2}\overline{x}_{2,2}$.
\item For every $n \ge 3$, equality holds in~\eqref{eq:joint-cll} if and only if $X$ satisfies one of the following three conditions:
\begin{enumerate}[label=(\roman*), leftmargin=2em]
\item at least one row of $X$ is the zero vector;
\item $X = D P$ is a monomial matrix (the product of an invertible diagonal matrix $D \in \mathrm{GL}_n(\mathbb{C})$ and a permutation matrix $P$); or
\item $X$ has no zero row, $\rk(X) = 1$, and within every row all $n$ entries have equal modulus (equivalently, $X = u v^\top$ with $u \in (\mathbb{C}^\times)^n$ and $|v_1| = \dots = |v_n| > 0$).
\end{enumerate}
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:joint-cll} immediately determines the exact linear-combination extremum across all real slopes $t \in \mathbb{R}$.

\begin{corollary}[Sharp linear trade-off for all real slopes]
\label{cor:linear-tradeoff}
For every integer $n \ge 2$ and every real parameter $t \in \mathbb{R}$,
\begin{equation}
\label{eq:linear-tradeoff}
\max_{\substack{X \in \mathbb{C}^{n \times n} \\ \|R_1\|_2 = \dots = \|R_n\|_2 = 1}}
\Bigl(|\perm_n(X)|^2 + t\,|\det_n(X)|^2\Bigr)
\;=\; \max\{C_n,\; 1 + t\}.
\end{equation}
For $t \le C_n - 1$ the maximum $C_n$ is attained at $n^{-1/2} J_n$; for $t \ge C_n - 1$ the maximum $1 + t$ is attained at $I_n$.
\end{corollary}

\begin{proof}
Under unit row norms, $|\det_n(X)|^2 \in [0, 1]$ by~\eqref{eq:hadamard}. If $t \le C_n - 1$, then~\eqref{eq:joint-cll} gives $|\perm_n(X)|^2 + t|\det_n(X)|^2 \le |\perm_n(X)|^2 + (C_n - 1)|\det_n(X)|^2 \le C_n$ (attained at $n^{-1/2} J_n$). If $t \ge C_n - 1$, then writing $t = (C_n - 1) + (t - C_n + 1)$ and applying~\eqref{eq:joint-cll} and~\eqref{eq:hadamard} yields $|\perm_n(X)|^2 + t|\det_n(X)|^2 \le C_n + (t - C_n + 1)\cdot 1 = 1 + t$ (attained at $I_n$).
\end{proof}

Let us contrast Theorem~\ref{thm:joint-cll} with the separate inequalities~\eqref{eq:hadamard} and~\eqref{eq:cll}. Adding $(C_n - 1)$ times~\eqref{eq:hadamard} to~\eqref{eq:cll} would yield only $|\perm_n(X)|^2 + (C_n - 1)|\det_n(X)|^2 \le (2C_n - 1)\prod_{i=1}^n \|R_i\|_2^2$; Theorem~\ref{thm:joint-cll} absorbs the entire super-exponentially growing term $(C_n - 1)|\det_n(X)|^2$ onto the left-hand side with \emph{zero} increase on the right-hand side. On the equality side for $n \ge 3$ and nonzero rows, adding $(C_n - 1)|\det_n(X)|^2$ retains all rank-$1$ extremizers of~\cite[Theorem~1.1]{CarlenLiebLoss2006} and adjoins precisely the monomial matrices $D P$, while strictly excluding all non-monomial unitary matrices (for example, $X = \bigl(\begin{smallmatrix} 1 & 1 \\ -1 & 1 \end{smallmatrix}\bigr) \oplus (1)$ has orthogonal rows, $|\det_3(X)|^2 = 4 = \prod \|R_i\|_2^2$, and $\perm_3(X) = 0$, leaving a strict defect of $4 > 0$).

To formulate our sum-of-squares results precisely, we distinguish carefully between holomorphic and mixed complex SOS positivity. A real-valued polynomial $F(X, \overline{X}) \in \mathbb{R}[\Re X, \Im X]$ is a \emph{mixed Hermitian sum of squares} (written $F \in \Sigma^2_{\mathbb{C}}$) if $F(X,\overline{X}) = \sum_{\alpha} c_\alpha |p_\alpha(X, \overline{X})|^2$ for positive rationals $c_\alpha \in \mathbb{Q}_{>0}$ and polynomials $p_\alpha \in \mathbb{Q}[X, \overline{X}]$ (in particular, a rational-coefficient real polynomial sum of squares in $\mathbb{Q}[\Re X, \Im X]$, since $|p_\alpha|^2 = (\Re p_\alpha)^2 + (\Im p_\alpha)^2$; for polynomials invariant under overall complex conjugation $X \leftrightarrow \overline{X}$, membership in $\Sigma^2_{\mathbb{C}}$ is equivalent to admitting a rational-coefficient real SOS representation in $\mathbb{Q}[\Re X, \Im X]$, and restricting to $X \in \mathbb{R}^{n \times n}$ yields a rational real sum of squares in $\mathbb{R}[X]$). Allowing $p_\alpha$ to depend on both $X$ and $\overline{X}$ is essential: a purely \emph{holomorphic} Hermitian SOS representation $\sum_\alpha |p_\alpha(X)|^2$ does not exist even for the ordinary row-norm Carlen--Lieb--Loss defect $C_n \prod_{i=1}^n \|R_i\|_2^2 - |\perm_n(X)|^2$, because its coefficient matrix on degree-$n$ row-multilinear monomials in $X$ is $C_n I_{n^n} - v v^*$ (where $v$ is the indicator vector of the $n!$ permutation monomials, so $\|v\|_2^2 = n!$), which has the negative eigenvalue $C_n - n! < 0$ for every $n \ge 2$.

\begin{theorem}[All-order mixed Hermitian SOS proofs for Carlen--Lieb--Loss, Hadamard, and partial joint bounds]
\label{thm:all-n-sos}
For every integer $n \ge 2$, the following real-valued multihomogeneous polynomials in $(X, \overline{X})$ admit explicit, rational-coefficient mixed Hermitian sum-of-squares representations in $\Sigma^2_{\mathbb{C}}$ (and hence rational real sum-of-squares representations in $\mathbb{R}[X]$ for $X \in \mathbb{R}^{n \times n}$):
\begin{enumerate}[label=(\alph*), leftmargin=2em]
\item \emph{Ordinary Carlen--Lieb--Loss (row-norm and Frobenius forms):}
\begin{equation}
\label{eq:cll-sos}
C_n \prod_{i=1}^n \|R_i\|_2^2 - |\perm_n(X)|^2 \;\in\; \Sigma^2_{\mathbb{C}},
\qquad
\left(\frac{n!}{n^n}\right)^2 \|X\|_F^{2n} - |\perm_n(X)|^2 \;\in\; \Sigma^2_{\mathbb{C}},
\end{equation}
where $\|X\|_F^2 := \sum_{i=1}^n \|R_i\|_2^2$ is the squared Frobenius norm.
\item \emph{Hadamard's inequality (row-norm and Frobenius forms):}
\begin{equation}
\label{eq:had-sos}
\prod_{i=1}^n \|R_i\|_2^2 - |\det_n(X)|^2 \;\in\; \Sigma^2_{\mathbb{C}},
\qquad
n^{-n} \|X\|_F^{2n} - |\det_n(X)|^2 \;\in\; \Sigma^2_{\mathbb{C}}.
\end{equation}
\item \emph{All-order partial joint Carlen--Lieb--Loss:}
\begin{equation}
\label{eq:partial-joint-sos}
C_n \prod_{i=1}^n \|R_i\|_2^2 - |\perm_n(X)|^2 - C_n \frac{n-2}{2(n-1)} |\det_n(X)|^2 \;\in\; \Sigma^2_{\mathbb{C}}.
\end{equation}
At $n = 3$, the coefficient $C_3 \frac{3-2}{2(3-1)} = \frac{4}{3} \cdot \frac{1}{4} = \frac{1}{3} = C_3 - 1$ matches the sharp constant, yielding a purely algebraic proof of Theorem~\ref{thm:joint-cll} for $n = 3$.
\end{enumerate}
\end{theorem}

For $n \ge 4$, the elementary partial joint SOS coefficient $C_n \frac{n-2}{2(n-1)}$ falls strictly below $C_n - 1$ (for example, at $n = 4$, $\frac{3}{4} < \frac{5}{4}$). Even so, the sharp joint defect still admits exact sharp sum-of-squares certificates in low orders.

\begin{proposition}[Exact sharp joint SOS certificates at $n = 3$ over $\mathbb{C}$ and $n = 4$ over $\mathbb{R}$]
\label{prop:low-order-sos}
\leavevmode
\begin{enumerate}[label=(\alph*), leftmargin=2em]
\item At $n = 3$, for each row $r \in \{1,2,3\}$ (with remaining rows $\{p,q\}$) and each column $a \in \{1,2,3\}$ (with remaining columns $\{b,c\}$), set
\begin{equation}
\label{eq:m-ra}
m_{r,a}(X) \;:=\; \bigl(x_{p,a}x_{q,a}\overline{x}_{r,a},\; x_{p,a}x_{q,b}\overline{x}_{r,b},\; x_{p,b}x_{q,a}\overline{x}_{r,b},\; x_{p,a}x_{q,c}\overline{x}_{r,c},\; x_{p,c}x_{q,a}\overline{x}_{r,c}\bigr)^\top,
\end{equation}
and let
\begin{equation}
\label{eq:Q5}
Q \;:=\;
\begin{pmatrix}
4 & -1 & -1 & -1 & -1 \\
-1 & 6 & 2 & -3 & -4 \\
-1 & 2 & 6 & -4 & -3 \\
-1 & -3 & -4 & 6 & 2 \\
-1 & -4 & -3 & 2 & 6
\end{pmatrix}.
\end{equation}
Then $Q$ is positive semidefinite of rank $4$ with exact spectrum $\Spec(Q) = \{15, 5, 5, 3, 0\}$, each quadratic form $m_{r,a}(X)^* Q m_{r,a}(X)$ is invariant under exchanging $p \leftrightarrow q$ or $b \leftrightarrow c$, and identically for all $X \in \mathbb{C}^{3 \times 3}$,
\begin{equation}
\label{eq:n3-gram}
12 \prod_{i=1}^3 \|R_i\|_2^2 - 9|\perm_3(X)|^2 - 3|\det_3(X)|^2 \;=\; \sum_{r=1}^3 \sum_{a=1}^3 m_{r,a}(X)^* Q\, m_{r,a}(X).
\end{equation}
\item At $n = 4$, the sharp real joint defect
\[
\frac{9}{4} \prod_{i=1}^4 \|R_i\|_2^2 - \perm_4(X)^2 - \frac{5}{4} \det_4(X)^2
\]
is an exact rational sum of squares in $\mathbb{R}[X]$, certified by an explicit $29$-parameter symmetry-invariant rational Gram matrix whose weight-$0$ ($40 \times 40$) and six weight-$2$ ($32 \times 32$) blocks satisfy $Q_b \mathbf{1} = 0$ and whose leading $39 \times 39$ and $31 \times 31$ principal submatrices have strictly positive exact $LDL^\top$ pivots (establishing positive semidefiniteness of ranks $39$ and $31$, respectively).
\end{enumerate}
\end{proposition}

\subsection{Relation to prior work}

Several strands of the literature on permanent inequalities, quantum many-body bounds, and correlation matrices connect directly to our methods and should be distinguished explicitly from our new contributions:
\begin{itemize}[leftmargin=1.5em]
\item \emph{Elementary proofs of the Carlen--Lieb--Loss inequality.} In addition to multilinear interpolation, Carlen, Lieb, and Loss gave a second, elementary AM--GM inductive proof in~\cite[\S3, (3.4)--(3.8)]{CarlenLiebLoss2006} whose cross-term mixing weight $\alpha = (N - K)/N$ reduces at $N = n, K = k + 1$ to the exact weights $\frac{n-k-1}{n}$ and $\frac{k+1}{n}$ appearing in Lemma~\ref{lem:comm-sos}(b). In mathematical physics, Tennie, Vedral, and Schilling~\cite[Appendix~A, (A3)--(A5)]{TennieVedralSchilling2017} independently combined two Cauchy--Schwarz estimates with the same weights (under complementary indices $d = n, N = n - k$) to bound hard-core bosonic occupation numbers. Keeping the Lagrange square remainders discarded in those estimates recovers our single-step identity~\eqref{eq:step-sos}; our contribution in Section~\ref{sec:sos} is to organize these remainders via the squarefree raising--lowering commutation identity in $\mathbb{Q}[X,\overline{X}]$, telescope them to explicit polynomial SOS identities (including the Frobenius Muirhead transfer; cf.~\cite{Reznick1989}), and couple the first step algebraically with $|\det_n(X)|^2$.
\item \emph{Permanent norms and subset-convolution bounds.} Cobos, K\"uhn, and Peetre~\cite{CobosKuhnPeetre2006} independently determined the norm of the permanent as a multilinear form over $\mathbb{R}$ and $\mathbb{C}$, while Roos~\cite{Roos2019,Roos2025} established generalized Hadamard-type inequalities for permanents and hafnians via subset-convolution techniques. None of these results incorporate the sharp simultaneous determinant term $(C_n - 1)|\det_n(X)|^2$ of Theorem~\ref{thm:joint-cll}.
\item \emph{Correlation-matrix determinant bounds and Schur complementarity.} The equicorrelation determinant bound $\det(G) \le D_n(r)$ used in Lemma~\ref{lem:hermite-det} is already known in the statistics and matrix-inequality literature from Gao, Kirillova, and Tong~\cite[Corollary~1.2]{GaoKirillovaTong2019} and Neubauer and Watkins~\cite[Corollary~4.2]{NeubauerWatkins2006} (in the lineage of trace-based eigenvalue bounds~\cite{WolkowiczStyan1980}); we include a short, self-contained Hermite-interpolation proof directly covering complex Hermitian matrices. Likewise, the weaker PSD complementarity inequality $\per(G) + (n!-1)\det(G) \le n!\prod_i G_{i,i}$ recorded in Proposition~\ref{prop:psd-bridge}(a) can also be deduced from Bapat--Sunder's extremal Schur-power results~\cite{BapatSunder1986}.
\end{itemize}

\subsection{Proof strategy and organization}

As we show in Proposition~\ref{prop:psd-bridge} below, one cannot deduce Theorem~\ref{thm:joint-cll} from the weaker Gram-matrix bound $|\perm_n(X)|^2 + (n!-1)|\det_n(X)|^2 \le n!\prod_i \|R_i\|_2^2$ via the naive affine Gram-permanent bridge~\eqref{eq:naive-bridge}. Instead, our proof of Theorem~\ref{thm:joint-cll} for $n \ge 4$ splits by the root-mean-square off-diagonal row correlation
\[
r \;:=\; \left(\frac{1}{n(n-1)} \sum_{i \neq j} |G_{i,j}|^2\right)^{1/2} \;\in\; [0,1]
\]
of the row-normalized Gram matrix $G = X X^*$:
\begin{itemize}[leftmargin=1.5em]
\item \emph{High-correlation regime ($r \ge r_0$)}: ordering the least-correlated pair of rows first and applying our squarefree raising--lowering norm bound gives $|\perm_n(X)|^2 \le C_n\bigl(1 - \frac{n-2}{2(n-1)}(1-r^2)\bigr)$ (Lemma~\ref{lem:min-corr-perm}), while the equicorrelation determinant bound gives $\det(G) \le D_n(r) := (1-r)^{n-1}(1+(n-1)r)$ (Lemma~\ref{lem:hermite-det}).
\item \emph{Low-correlation regime ($r \le r_0$)}: deleting a row with at least average squared correlation to form $Y \in \mathbb{C}^{(n-1)\times n}$, expanding $|\perm_n(X)|^2 \le \per(Y Y^*) \le \per(|Y Y^*|)$, and applying a root-mean-square symmetrization bound for nonnegative symmetric matrices (Lemma~\ref{lem:rms-symm}) gives $|\perm_n(X)|^2 \le E_{n-1}(r) := \per((1-r)I_{n-1} + r J_{n-1})$ (Lemma~\ref{lem:low-corr-perm}).
\end{itemize}
Monotonicity reduces both regimes to a single explicit rational cutpoint $r_0(n)$, yielding strict positive margins on $(0,1)$ for all $n \ge 4$ (verified by exact rational arithmetic for $4 \le n \le 10$ and an elementary analytic proof for all $n \ge 11$). Strictness on $(0,1)$ immediately forces any equality matrix ($n \ge 4$) to satisfy $r = 0$ (unitary, where permanent Cauchy--Binet plus unique factorization forces a monomial matrix) or $r = 1$ (rank $1$ with constant-modulus rows).

Section~\ref{sec:sos} develops the squarefree raising--lowering commutation identity and proves Theorem~\ref{thm:all-n-sos} (which already settles Theorem~\ref{thm:joint-cll} at $n = 2, 3$). Section~\ref{sec:all-n} proves the correlation lemmas, closes Theorem~\ref{thm:joint-cll} for all $n \ge 4$, and completes the equality classification for all $n \ge 3$. Section~\ref{sec:certs-and-psd} proves Proposition~\ref{prop:low-order-sos}, establishes the PSD complementarity bound and naive-bridge counterexample (Proposition~\ref{prop:psd-bridge}), discusses open problems, and documents the standalone exact verifier.

\section{Squarefree Raising--Lowering Operators and All-Order SOS Proofs}
\label{sec:sos}

For integers $0 \le k \le n$, identify $\mathbb{C}^{\binom{n}{k}}$ with the space of tuples $f = (f_S)_{S \subseteq [n],\, |S| = k}$ indexed by $k$-element subsets of $[n] := \{1,\dots,n\}$, equipped with the standard Euclidean norm $\|f\|_2^2 := \sum_{|S|=k} |f_S|^2$. Given a vector $z = (z_1,\dots,z_n) \in \mathbb{C}^n$, define the \emph{squarefree raising operator} $M_z : \mathbb{C}^{\binom{n}{k}} \to \mathbb{C}^{\binom{n}{k+1}}$ ($0 \le k \le n-1$) and the \emph{adjoint-conjugated lowering operator} $D_z : \mathbb{C}^{\binom{n}{k}} \to \mathbb{C}^{\binom{n}{k-1}}$ ($1 \le k \le n$) by
\begin{equation}
\label{eq:Mz-Dz}
(M_z f)_T \;:=\; \sum_{i \in T} z_i f_{T \setminus \{i\}} \quad (|T| = k+1),
\qquad
(D_z f)_U \;:=\; \sum_{i \notin U} \overline{z}_i f_{U \cup \{i\}} \quad (|U| = k-1).
\end{equation}

\begin{lemma}[Squarefree raising--lowering commutation and exact SOS defect]
\label{lem:comm-sos}
Let $1 \le k \le n-1$, $z \in \mathbb{C}^n$, and $f = (f_S)_{|S|=k} \in \mathbb{C}^{\binom{n}{k}}$. Set $B := \|z\|_2^2 \|f\|_2^2$ and $T_0 := \sum_{|S|=k} |f_S|^2 \sum_{i \in S} |z_i|^2$. Then:
\begin{enumerate}[label=(\alph*), leftmargin=2em]
\item $\|M_z f\|_2^2 - \|D_z f\|_2^2 \;=\; B - 2 T_0$.
\item Defining the nonnegative mixed Hermitian sums of squares
\begin{align*}
U_k(z, f) &\;:=\; \sum_{|T|=k+1} \sum_{\substack{i,j \in T \\ i < j}} \bigl|z_i f_{T \setminus \{i\}} - z_j f_{T \setminus \{j\}}\bigr|^2, \\
V_k(z, f) &\;:=\; \sum_{|U|=k-1} \sum_{\substack{i,j \notin U \\ i < j}} \bigl|\overline{z}_i f_{U \cup \{i\}} - \overline{z}_j f_{U \cup \{j\}}\bigr|^2,
\end{align*}
we have the exact identity
\begin{equation}
\label{eq:step-sos}
\frac{(k+1)(n-k)}{n}\,\|z\|_2^2 \|f\|_2^2 - \|M_z f\|_2^2
\;=\; \frac{n-k-1}{n}\,U_k(z, f) + \frac{k+1}{n}\,V_k(z, f).
\end{equation}
In particular, $\|M_z f\|_2^2 \le \frac{(k+1)(n-k)}{n}\|z\|_2^2 \|f\|_2^2$ for all $z \in \mathbb{C}^n$ and $f \in \mathbb{C}^{\binom{n}{k}}$.
\end{enumerate}
\end{lemma}

\begin{proof}
For part~(a), expanding $\|M_z f\|_2^2 = \sum_{|T|=k+1} \sum_{i,j \in T} z_i \overline{z}_j f_{T \setminus \{i\}} \overline{f_{T \setminus \{j\}}}$ and splitting into diagonal terms ($i = j$, parametrized by $S = T \setminus \{i\}$ and $i \notin S$) and off-diagonal terms ($i \neq j$, parametrized by $U = T \setminus \{i,j\}$ and distinct $i,j \notin U$) yields
\[
\|M_z f\|_2^2 \;=\; (B - T_0) + \sum_{|U|=k-1} \sum_{\substack{i,j \notin U \\ i \neq j}} z_i \overline{z}_j f_{U \cup \{j\}} \overline{f_{U \cup \{i\}}}.
\]
Similarly, expanding
\[
\|D_z f\|_2^2 \;=\; \sum_{|U|=k-1} \sum_{i,j \notin U} \overline{z}_i z_j f_{U \cup \{i\}} \overline{f_{U \cup \{j\}}}
\]
gives the diagonal sum $\sum_{|S|=k} |f_S|^2 \sum_{i \in S} |z_i|^2 = T_0$, while swapping the dummy indices $i \leftrightarrow j$ in the off-diagonal sum reproduces the exact same off-diagonal expression. Subtracting the two expansions gives $\|M_z f\|_2^2 - \|D_z f\|_2^2 = B - 2T_0$.

For part~(b), applying the elementary Lagrange identity $\sum_{1 \le a < b \le m} |w_a - w_b|^2 = m \sum_{a=1}^m |w_a|^2 - \bigl|\sum_{a=1}^m w_a\bigr|^2$ to each $(k+1)$-subset $T$ (with $m = k+1$) and each $(k-1)$-subset $U$ (with $m = n - k + 1$) yields
\begin{align*}
U_k(z, f) &\;=\; (k+1)(B - T_0) - \|M_z f\|_2^2, \\
V_k(z, f) &\;=\; (n - k + 1) T_0 - \|D_z f\|_2^2 \;=\; B + (n - k - 1) T_0 - \|M_z f\|_2^2,
\end{align*}
where the last equality substitutes $\|D_z f\|_2^2 = \|M_z f\|_2^2 - B + 2T_0$ from part~(a). Taking the convex combination $\frac{n-k-1}{n} U_k + \frac{k+1}{n} V_k$ eliminates $T_0$ identically and yields~\eqref{eq:step-sos}. Note that both weights $\frac{n-k-1}{n} \ge 0$ and $\frac{k+1}{n} > 0$ are nonnegative for $1 \le k \le n-1$.
\end{proof}

We also record the elementary exterior-algebra SOS representation of Hadamard's inequality and its two-row coupling with $M_z$.

\begin{lemma}[Exterior-algebra Hadamard SOS and two-row permanent--determinant coupling]
\label{lem:had-and-tworow}
Let $X \in \mathbb{C}^{n \times n}$ ($n \ge 2$) have rows $R_1,\dots,R_n \in \mathbb{C}^n$.
\begin{enumerate}[label=(\alph*), leftmargin=2em]
\item For any $(k-1)$-form $V \in \bigwedge^{k-1} \mathbb{C}^n$ ($1 \le k \le n$, with the convention $\bigwedge^{-1}\mathbb{C}^n := \{0\}$) and any vector $R \in \mathbb{C}^n$,
\begin{equation}
\label{eq:ext-lagrange}
\|V\|_2^2 \|R\|_2^2 - \|V \wedge R\|_2^2 \;=\; \|\iota_{\overline{R}} V\|_2^2,
\end{equation}
where $\iota_{\overline{R}} : \bigwedge^{k-1} \mathbb{C}^n \to \bigwedge^{k-2} \mathbb{C}^n$ denotes interior contraction by the Hermitian dual linear functional $v \mapsto \langle v, R \rangle$ (explicitly, $(\iota_{\overline{R}} V)_U = \sum_{j \notin U} \operatorname{sgn}(j, U) \overline{R}_j V_{U \cup \{j\}}$ in the standard exterior basis, with $\operatorname{sgn}(j, U) := (-1)^{|\{u \in U : u < j\}|}$). Consequently, for every $1 \le m \le n$,
\begin{equation}
\label{eq:had-telescope}
\|R_1 \wedge \dots \wedge R_m\|_2^2 \prod_{j=m+1}^n \|R_j\|_2^2 - |\det_n(X)|^2
\;=\; \sum_{k=m+1}^n \left(\prod_{j=k+1}^n \|R_j\|_2^2\right) \bigl\|\iota_{\overline{R}_k}(R_1 \wedge \dots \wedge R_{k-1})\bigr\|_2^2 \;\in\; \Sigma^2_{\mathbb{C}}.
\end{equation}
\item For the first two rows $x = R_1$, $y = R_2$, writing $f^{(2)} = M_y(x) = (x_i y_j + x_j y_i)_{1 \le i < j \le n}$, we have
\begin{equation}
\label{eq:two-row-sos}
\frac{2(n-1)}{n}\|x\|_2^2 \|y\|_2^2 - \|f^{(2)}\|_2^2 - \frac{n-2}{n}\|x \wedge y\|_2^2
\;=\; \frac{2}{n} \sum_{1 \le i < j \le n} |x_i \overline{y}_i - x_j \overline{y}_j|^2.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For part~(a), if $R = 0$ both sides of~\eqref{eq:ext-lagrange} vanish. Otherwise pick an orthonormal basis $e_1,\dots,e_n$ of $\mathbb{C}^n$ with $e_1 = R / \|R\|_2$, and decompose $V = e_1 \wedge A + B$ where $A, B$ lie in the exterior algebra of $\spn\{e_2,\dots,e_n\}$ (with $A = 0$ when $k = 1$). Because interior contraction by the Hermitian dual functional $v \mapsto \langle v, R \rangle$ is unitarily equivariant and maps $e_1 \mapsto \|R\|_2$ while annihilating $e_2,\dots,e_n$, we have $\|V\|_2^2 = \|A\|_2^2 + \|B\|_2^2$, $\|V \wedge R\|_2^2 = \|R\|_2^2 \|B \wedge e_1\|_2^2 = \|R\|_2^2 \|B\|_2^2$, and $\|\iota_{\overline{R}} V\|_2^2 = \|R\|_2^2 \|A\|_2^2$. Subtracting gives~\eqref{eq:ext-lagrange}. Setting $V_k := R_1 \wedge \dots \wedge R_k$ (so $\|V_n\|_2^2 = |\det_n(X)|^2$) and telescoping~\eqref{eq:ext-lagrange} from $k = m+1$ to $n$ yields~\eqref{eq:had-telescope}, where each component of $\iota_{\overline{R}_k}(V_{k-1})$ is a polynomial in $(X, \overline{X})$.

For part~(b), direct expansion with $\langle x, y \rangle := \sum_{i=1}^n x_i \overline{y}_i$ gives
\begin{align*}
\|f^{(2)}\|_2^2 &\;=\; \sum_{1 \le i < j \le n} |x_i y_j + x_j y_i|^2 \;=\; \|x\|_2^2 \|y\|_2^2 + |\langle x, y \rangle|^2 - 2\sum_{i=1}^n |x_i \overline{y}_i|^2, \\
\|x \wedge y\|_2^2 &\;=\; \sum_{1 \le i < j \le n} |x_i y_j - x_j y_i|^2 \;=\; \|x\|_2^2 \|y\|_2^2 - |\langle x, y \rangle|^2.
\end{align*}
Substituting both identities into the left-hand side of~\eqref{eq:two-row-sos} cancels $\|x\|_2^2 \|y\|_2^2$ and yields
\[
2 \sum_{i=1}^n |x_i \overline{y}_i|^2 - \frac{2}{n} \left|\sum_{i=1}^n x_i \overline{y}_i\right|^2
\;=\; \frac{2}{n} \sum_{1 \le i < j \le n} |x_i \overline{y}_i - x_j \overline{y}_j|^2. \qedhere
\]
\end{proof}

We now assemble Theorem~\ref{thm:all-n-sos}.

\begin{proof}[Proof of Theorem~\ref{thm:all-n-sos}]
For $k = 1,\dots,n$, define the $k$-th layer vector $f^{(k)} \in \mathbb{C}^{\binom{n}{k}}$ whose entry on $S \subseteq [n]$ ($|S| = k$) is the permanent of the $k \times k$ submatrix of $X$ on rows $1,\dots,k$ and columns $S$. Then $f^{(1)} = R_1$ (so $\|f^{(1)}\|_2^2 = \|R_1\|_2^2$), $f^{(k+1)} = M_{R_{k+1}} f^{(k)}$ for $1 \le k \le n-1$, and $f^{(n)}_{[n]} = \perm_n(X)$ (so $\|f^{(n)}\|_2^2 = |\perm_n(X)|^2$). Denote the step constants by
\[
\gamma_k \;:=\; \frac{(k+1)(n-k)}{n} \qquad (1 \le k \le n-1).
\]
Observe that
\[
\prod_{k=1}^{n-1} \gamma_k \;=\; \frac{n!\,(n-1)!}{n^{n-1}} \;=\; \frac{(n!)^2}{n^n} \;=\; C_n.
\]

For part~(a), telescoping Lemma~\ref{lem:comm-sos}(b) across $k = 1,\dots,n-1$ yields the explicit mixed Hermitian SOS identity
\begin{equation}
\label{eq:cll-telescope}
\begin{aligned}
C_n \prod_{i=1}^n \|R_i\|_2^2 - |\perm_n(X)|^2
&\;=\; \sum_{k=1}^{n-1} \left(\prod_{j=k+2}^n \gamma_{j-1} \|R_j\|_2^2\right) \\
&\qquad\times \left(\frac{n-k-1}{n} U_k\bigl(R_{k+1}, f^{(k)}\bigr) + \frac{k+1}{n} V_k\bigl(R_{k+1}, f^{(k)}\bigr)\right),
\end{aligned}
\end{equation}
where an empty product equals $1$. Since every entry of $f^{(k)}$ is a polynomial in $X$ and every $\|R_j\|_2^2 = \sum_{\ell=1}^n |x_{j,\ell}|^2$ is a sum of squared moduli, the right-hand side of~\eqref{eq:cll-telescope} lies in $\Sigma^2_{\mathbb{C}}$.

To pass from row norms to the Frobenius norm in both parts~(a) and~(b), write $r_i := \|R_i\|_2^2 \in \Sigma^2_{\mathbb{C}}$ ($1 \le i \le n$), so $\|X\|_F^{2n} - n^n \prod_{i=1}^n r_i = (\sum_{i=1}^n r_i)^n - n^n \prod_{i=1}^n r_i$. Expanding $(\sum_{i=1}^n r_i)^n$ and grouping by partitions $\lambda \vdash n$ writes
\[
\left(\sum_{i=1}^n r_i\right)^n - n^n \prod_{i=1}^n r_i
\;=\; \sum_{\lambda \vdash n} w_\lambda \bigl(M_\lambda(r) - M_{(1,\dots,1)}(r)\bigr),
\]
where each partition $\lambda = (\lambda_1 \ge \dots \ge \lambda_n \ge 0) \vdash n$ is padded with zeros to length $n$ with exponent multiplicities $m_a(\lambda) := |\{i : \lambda_i = a\}|$, $M_\lambda(r) := \sum_{\sigma \in S_n} \prod_{i=1}^n r_{\sigma(i)}^{\lambda_i}$, each weight $w_\lambda = \frac{n!}{(\prod_{i=1}^n \lambda_i!)(\prod_{a \ge 0} m_a(\lambda)!)} > 0$ is a positive rational number satisfying $n! \sum_{\lambda \vdash n} w_\lambda = n^n$, and every partition $\lambda \vdash n$ majorizes $(1,\dots,1)$. By Muirhead's finite sequence of elementary Robin-Hood transfers~\cite{Muirhead1903} (decrementing an exponent $a$ and incrementing an exponent $b$ with $a \ge b + 2$), each difference $M_\lambda(r) - M_{(1,\dots,1)}(r)$ is a nonnegative rational combination of elementary two-variable differences
\[
r_i^a r_j^b + r_i^b r_j^a - r_i^{a-1} r_j^{b+1} - r_i^{b+1} r_j^{a-1}
\;=\; r_i^b r_j^b (r_i - r_j)^2 \sum_{t=0}^{a-b-2} r_i^t r_j^{a-b-2-t}
\]
multiplied by monomials in the remaining $r_\ell$. Since each $r_k = \sum_{s=1}^n |x_{k,s}|^2 \in \Sigma^2_{\mathbb{C}}$, each difference $r_i - r_j \in \mathbb{Q}[X, \overline{X}]$ is real-valued (so $(r_i - r_j)^2 = |r_i - r_j|^2 \in \Sigma^2_{\mathbb{C}}$), and $\Sigma^2_{\mathbb{C}}$ is closed under addition and multiplication, we obtain $\|X\|_F^{2n} - n^n \prod_{i=1}^n \|R_i\|_2^2 \in \Sigma^2_{\mathbb{C}}$ for all $n \ge 2$ (compare also Hurwitz's SOS proof of AM--GM~\cite{Hurwitz1891}). Adding $\bigl(\frac{n!}{n^n}\bigr)^2 (\|X\|_F^{2n} - n^n \prod r_i)$ to~\eqref{eq:cll-telescope} proves the second relation in~\eqref{eq:cll-sos}, while setting $m = 1$ in~\eqref{eq:had-telescope} and adding $n^{-n}(\|X\|_F^{2n} - n^n \prod r_i)$ proves both relations in~\eqref{eq:had-sos}.

For part~(c), let $c_{\mathrm{tail}} := \prod_{k=2}^{n-1} \gamma_k = C_n / \gamma_1 = \frac{n}{2(n-1)} C_n$ (with $c_{\mathrm{tail}} = 1$ at $n = 2$), and set $\alpha_n := c_{\mathrm{tail}} \frac{n-2}{n} = C_n \frac{n-2}{2(n-1)}$. Multiplying~\eqref{eq:two-row-sos} by $c_{\mathrm{tail}} \prod_{j=3}^n \|R_j\|_2^2$, adding the $k \ge 2$ tail of the raising--lowering telescope~\eqref{eq:cll-telescope} (which converts $c_{\mathrm{tail}} \|f^{(2)}\|_2^2 \prod_{j=3}^n \|R_j\|_2^2 - |\perm_n(X)|^2$ into $\Sigma^2_{\mathbb{C}}$), and adding $\alpha_n$ times the $m = 2$ case of~\eqref{eq:had-telescope} (which converts $\|R_1 \wedge R_2\|_2^2 \prod_{j=3}^n \|R_j\|_2^2 - |\det_n(X)|^2$ into $\Sigma^2_{\mathbb{C}}$) gives the exact identity
\begin{equation}
\label{eq:partial-joint-explicit}
\begin{aligned}
&C_n \prod_{i=1}^n \|R_i\|_2^2 - |\perm_n(X)|^2 - \alpha_n |\det_n(X)|^2 \\
&\quad\;=\; \frac{2 c_{\mathrm{tail}}}{n} \left(\prod_{j=3}^n \|R_j\|_2^2\right) \sum_{1 \le i < j \le n} \bigl|x_{1,i}\overline{x}_{2,i} - x_{1,j}\overline{x}_{2,j}\bigr|^2 \\
&\qquad + \sum_{k=2}^{n-1} \left(\prod_{j=k+2}^n \gamma_{j-1} \|R_j\|_2^2\right)
\left(\frac{n-k-1}{n} U_k\bigl(R_{k+1}, f^{(k)}\bigr) + \frac{k+1}{n} V_k\bigl(R_{k+1}, f^{(k)}\bigr)\right) \\
&\qquad + \alpha_n \sum_{k=3}^n \left(\prod_{j=k+1}^n \|R_j\|_2^2\right) \bigl\|\iota_{\overline{R}_k}(R_1 \wedge \dots \wedge R_{k-1})\bigr\|_2^2,
\end{aligned}
\end{equation}
which lies in $\Sigma^2_{\mathbb{C}}$ for all $n \ge 2$. At $n = 3$, $C_3 = 4/3$ and $\alpha_3 = \frac{4}{3} \cdot \frac{1}{4} = \frac{1}{3} = C_3 - 1$, proving~\eqref{eq:joint-cll} at $n = 3$.
\end{proof}

\section{All-Order Proof and Complete Equality Classification}
\label{sec:all-n}

We now prove Theorem~\ref{thm:joint-cll} for all $n \ge 4$ and establish the complete equality classification for all $n \ge 3$. By multihomogeneity of~\eqref{eq:joint-cll} in the rows $R_1,\dots,R_n$, whenever any row vanishes both sides equal $0$, and otherwise rescaling each nonzero row to unit Euclidean norm preserves~\eqref{eq:joint-cll} as well as its equality condition. Throughout this section we therefore assume $\|R_i\|_2 = 1$ for every $1 \le i \le n$, set $G := X X^* \in \mathbb{C}^{n \times n}$ (so $G \succeq 0$ and $G_{i,i} = 1$), and define the root-mean-square off-diagonal row correlation
\begin{equation}
\label{eq:r-def}
r \;:=\; \left(\frac{1}{n(n-1)} \sum_{i \neq j} |G_{i,j}|^2\right)^{1/2} \;\in\; [0,1].
\end{equation}
Notice that $|G_{i,j}| = |\langle R_i, R_j \rangle| \le 1$ by Cauchy--Schwarz, so indeed $0 \le r \le 1$.

\subsection{Three correlation bounds}

\begin{lemma}[High-correlation permanent bound via minimum pairwise correlation]
\label{lem:min-corr-perm}
For every $n \ge 2$ and every $X \in \mathbb{C}^{n \times n}$ with unit-norm rows and RMS off-diagonal correlation $r \in [0,1]$,
\begin{equation}
\label{eq:high-perm}
|\perm_n(X)|^2 \;\le\; C_n \left(1 - \frac{n-2}{2(n-1)}(1 - r^2)\right).
\end{equation}
\end{lemma}

\begin{proof}
Pick a pair of distinct rows $x = R_p, y = R_q$ minimizing $|G_{p,q}|^2 = |\langle x, y \rangle|^2$. Since the minimum does not exceed the average, $|\langle x, y \rangle|^2 \le r^2$. Permuting rows (which leaves $\perm_n(X)$ invariant) to place $x, y$ in the first two positions, Lemma~\ref{lem:had-and-tworow}(b) together with $\|x\|_2 = \|y\|_2 = 1$ and the Cauchy--Schwarz inequality $n \sum_{i=1}^n |x_i \overline{y}_i|^2 \ge |\sum_{i=1}^n x_i \overline{y}_i|^2 = |\langle x, y \rangle|^2$ gives
\[
\|f^{(2)}\|_2^2
\;=\; 1 + |\langle x, y \rangle|^2 - 2\sum_{i=1}^n |x_i \overline{y}_i|^2
\;\le\; 1 + \left(1 - \frac{2}{n}\right)|\langle x, y \rangle|^2
\;\le\; 1 + \frac{n-2}{n} r^2.
\]
Applying Lemma~\ref{lem:comm-sos}(b) sequentially to the remaining $n - 2$ unit-norm rows multiplies this bound by $c_{\mathrm{tail}} = \frac{n}{2(n-1)} C_n$, yielding
\[
|\perm_n(X)|^2 \;\le\; C_n \cdot \frac{n}{2(n-1)}\left(1 + \frac{n-2}{n} r^2\right)
\;=\; C_n \left(1 - \frac{n-2}{2(n-1)}(1 - r^2)\right). \qedhere
\]
\end{proof}

\begin{lemma}[Equicorrelation determinant bound~\cite{NeubauerWatkins2006,GaoKirillovaTong2019}]
\label{lem:hermite-det}
For every $n \ge 2$ and every Hermitian positive semidefinite matrix $G \in \mathbb{C}^{n \times n}$ with $G_{i,i} = 1$ ($1 \le i \le n$) and RMS off-diagonal correlation $r \in [0,1]$,
\begin{equation}
\label{eq:hermite-det}
\det(G) \;\le\; D_n(r) \;:=\; (1 - r)^{n-1}\bigl(1 + (n-1)r\bigr).
\end{equation}
\end{lemma}

\begin{proof}
This bound is known from~\cite[Corollary~4.2]{NeubauerWatkins2006} and~\cite[Corollary~1.2]{GaoKirillovaTong2019} (cf.~\cite{WolkowiczStyan1980}); we include a short self-contained Hermite-interpolation proof directly valid for complex Hermitian matrices. If $r = 0$, then $G = I_n$ and $\det(G) = 1 = D_n(0)$. If $r = 1$, then $|G_{i,j}| = 1$ for all $i,j$; since $G \succeq 0$ has unit diagonal, every $2 \times 2$ principal minor vanishes, forcing $\rk(G) = 1 < n$ and $\det(G) = 0 = D_n(1)$. If $0 < r < 1$ and $\det(G) = 0$, then $\det(G) = 0 < D_n(r)$ holds directly.

Assume now that $0 < r < 1$ and all eigenvalues $\lambda_1,\dots,\lambda_n$ of $G$ are strictly positive. Then
\[
\sum_{i=1}^n \lambda_i \;=\; \tr(G) \;=\; n,
\qquad
\sum_{i=1}^n (\lambda_i - 1)^2 \;=\; \tr\bigl((G - I_n)^2\bigr) \;=\; n(n-1) r^2.
\]
Writing $\delta_i := \lambda_i - 1$, for each index $k$ we have $\delta_k = -\sum_{i \neq k} \delta_i$, so Cauchy--Schwarz gives $\delta_k^2 \le (n-1)\sum_{i \neq k} \delta_i^2 = (n-1)\bigl(n(n-1)r^2 - \delta_k^2\bigr)$, whence $n \delta_k^2 \le n(n-1)^2 r^2$ and therefore $\lambda_k \le 1 + (n-1)r$ for every $k$.

Set $a := 1 - r \in (0,1)$ and $b := 1 + (n-1)r > 1$, and let $q(x)$ be the unique quadratic Hermite interpolating polynomial satisfying $q(a) = \log a$, $q'(a) = 1/a$, and $q(b) = \log b$. For any $x \in (0, b] \setminus \{a, b\}$, choose $c \in \mathbb{R}$ so that $h(t) := \log t - q(t) - c(t - a)^2(t - b)$ vanishes at $t = x$. Then $h$ vanishes at $a$ (with multiplicity at least $2$), at $b$, and at $x$; three applications of Rolle's theorem on $(0, b)$ produce $\xi \in (0, b)$ with $h'''(\xi) = 0$, so $6c = (\log \xi)''' = 2 / \xi^3 > 0$. Because $x \le b$, we conclude that (with equality directly at $x \in \{a, b\}$)
\[
\log x - q(x) \;=\; \frac{1}{3 \xi^3}(x - a)^2(x - b) \;\le\; 0 \qquad\text{for all } x \in (0, b] \setminus \{a, b\},
\]
and hence $\log x \le q(x)$ for all $x \in (0, b]$.
Since $q$ has degree at most $2$, $\sum_{i=1}^n q(\lambda_i)$ depends solely on $\sum_{i=1}^n \lambda_i = n$ and $\sum_{i=1}^n (\lambda_i - 1)^2 = n(n-1)r^2$, which match the corresponding sums for the multiset consisting of $n - 1$ copies of $a$ and $1$ copy of $b$. Therefore
\[
\log \det(G) \;=\; \sum_{i=1}^n \log \lambda_i \;\le\; \sum_{i=1}^n q(\lambda_i) \;=\; (n-1)q(a) + q(b) \;=\; \log D_n(r),
\]
and exponentiating gives~\eqref{eq:hermite-det}.
\end{proof}

\begin{lemma}[RMS symmetrization bound for permanents of nonnegative symmetric matrices]
\label{lem:rms-symm}
Let $m \ge 1$, $r \ge 0$, and let $H \in \mathbb{R}_{\ge 0}^{m \times m}$ be a symmetric matrix with entrywise nonnegative entries, diagonal entries $H_{i,i} = 1$ ($1 \le i \le m$), and off-diagonal Frobenius sum $\sum_{i \neq j} H_{i,j}^2 = m(m-1)r^2$. Then
\begin{equation}
\label{eq:rms-symm}
\per(H) \;\le\; E_m(r) \;:=\; \per\bigl((1 - r)I_m + r J_m\bigr) \;=\; \sum_{k=0}^m \binom{m}{k} k!\, r^k (1 - r)^{m-k} \;=\; \sum_{k=0}^m \binom{m}{k} (!k)\, r^k,
\end{equation}
where $!k := k! \sum_{j=0}^k (-1)^j / j!$ denotes the $k$-th derangement number ($!0 = 1$, $!1 = 0$, $!k \ge 1$ for $k \ge 2$).
\end{lemma}

\begin{proof}
First note the two closed forms for $E_m(r) = \per((1-r)I_m + r J_m)$: splitting each diagonal entry as $(1-r) + r$ and expanding by choosing $m-k$ diagonal factors $(1-r)$ and taking the permanent $k! r^k$ of the remaining $k \times k$ block of $r J_m$ yields $\sum_{k=0}^m \binom{m}{k} k! r^k (1-r)^{m-k}$; directly grouping permutations $\sigma \in S_m$ by their number $k$ of non-fixed points yields $\sum_{k=0}^m \binom{m}{k} (!k) r^k$.

For $m = 1$, $H = (1)$ and $\per(H) = 1 = E_1(r)$. For $m = 2$, symmetry and $H_{1,2}^2 + H_{2,1}^2 = 2r^2$ force $H_{1,2} = H_{2,1} = r$, so $\per(H) = 1 + r^2 = E_2(r)$.

Assume now $m \ge 3$. The feasible set $\mathcal{K}_r$ of symmetric nonnegative matrices with unit diagonal and $\sum_{i \neq j} H_{i,j}^2 = m(m-1)r^2$ is compact and nonempty (containing $(1-r)I_m + r J_m$). Thus $\per$ attains its maximum on a nonempty compact subset $\mathcal{M} \subseteq \mathcal{K}_r$. Choose $H \in \mathcal{M}$ maximizing the total off-diagonal weight $S(H) := \sum_{1 \le p < q \le m} H_{p,q}$.

Fix any two distinct indices $i, j \in [m]$ and set $R := [m] \setminus \{i,j\}$. Write $u_a := H_{i,a} = H_{a,i}$ and $v_a := H_{j,a} = H_{a,j}$ for each $a \in R$, and form a new matrix $H' \in \mathcal{K}_r$ by replacing both $u_a$ and $v_a$ symmetrically with the root mean square
\[
w_a \;:=\; \sqrt{\frac{u_a^2 + v_a^2}{2}} \qquad (a \in R),
\]
while leaving $H_{i,j} = H_{j,i}$, all diagonal entries, and the submatrix on $R \times R$ unchanged. By construction, $H' \in \mathcal{K}_r$. We show $\per(H') \ge \per(H)$ by partitioning $S_m$ according to how a permutation $\sigma$ maps $\{i,j\}$ relative to $R$:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
\item \emph{$\sigma(\{i,j\}) = \{i,j\}$}: the product $\prod_{t=1}^m H_{t,\sigma(t)}$ does not involve any $u_a$ or $v_a$, so its value in $H'$ equals its value in $H$.
\item \emph{Exactly one of $\sigma(i), \sigma(j)$ lies in $\{i,j\}$}: then also exactly one of $\sigma^{-1}(i), \sigma^{-1}(j)$ lies in $\{i,j\}$. Pairing each such $\sigma$ with its conjugate $\tau := (i\,j)\sigma(i\,j)$ (which has the identical nonnegative weight $W \ge 0$ on $R$):
\begin{itemize}[leftmargin=1.5em]
\item if $\sigma$ fixes $i$ (so $\sigma(j) = b \in R$ and $\sigma(a) = j$ for some $a \in R$), then the pair $\{\sigma, \tau\}$ contributes $W (u_a u_b + v_a v_b)$ in $H$ and $2 W w_a w_b$ in $H'$; by Cauchy--Schwarz, $u_a u_b + v_a v_b \le \sqrt{u_a^2 + v_a^2}\sqrt{u_b^2 + v_b^2} = 2 w_a w_b$ (with equality when $a = b$).
\item if $\sigma(i) = j$ (so $\sigma(j) = b \in R$ and $\sigma(a) = i$ for some $a \in R$), then $\{\sigma, \tau\}$ contributes $W H_{i,j}(u_a v_b + v_a u_b) \le 2 W H_{i,j} w_a w_b$ by Cauchy--Schwarz.
\end{itemize}
\item \emph{Neither $\sigma(i), \sigma(j)$ nor $\sigma^{-1}(i), \sigma^{-1}(j)$ lies in $\{i,j\}$}: let $\{a,b\} := \{\sigma(i),\sigma(j)\} \subseteq R$ (distinct) and $\{c,d\} := \{\sigma^{-1}(i),\sigma^{-1}(j)\} \subseteq R$ (distinct; $\{a,b\}$ and $\{c,d\}$ may overlap). The four permutations obtained by independently swapping $(\sigma(i),\sigma(j))$ between $(a,b),(b,a)$ and $(\sigma^{-1}(i),\sigma^{-1}(j))$ between $(c,d),(d,c)$ are pairwise distinct and share the same nonnegative weight $W \ge 0$ on the remaining $(m-4)$ rows $R \setminus \{c,d\}$ to columns $R \setminus \{a,b\}$. Because the two row entries in $\{i,j\} \times R$ and the two column entries in $R \times \{i,j\}$ occupy four distinct matrix positions, the four-element orbit contributes
\[
W (u_a v_b + v_a u_b)(u_c v_d + v_c u_d) \;\le\; W (2 w_a w_b)(2 w_c w_d) \;=\; 4 W w_a w_b w_c w_d.
\]
\end{enumerate}
Summing over all orbits gives $\per(H') \ge \per(H)$, so $H' \in \mathcal{M}$. If $u_a \neq v_a$ for some $a \in R$, then $2 w_a = \sqrt{2(u_a^2 + v_a^2)} > u_a + v_a$, which forces $S(H') > S(H)$, contradicting the choice of $H$. Hence $H_{i,a} = H_{j,a}$ for all pairwise distinct $i, j, a \in [m]$. Since $m \ge 3$, any two off-diagonal entries of $H$ either share an index (and are immediately equal) or are disjoint (in which case $H_{p,q} = H_{p,q'} = H_{p',q'}$). Thus all off-diagonal entries of $H$ equal a single constant $c \ge 0$; the Frobenius constraint forces $c = r$, proving $\per(H) \le E_m(r)$.
\end{proof}

\begin{remark}[Layerwise refinement and weighted matching sums]
\label{rem:rms-layerwise}
Notice that every permutation orbit in cases~(1)--(3) of the proof of Lemma~\ref{lem:rms-symm} preserves the number of non-fixed points $|\operatorname{supp}(\sigma)| := |\{t \in [m] : \sigma(t) \neq t\}|$. Consequently, the same two-index RMS symmetrization proves the refined layerwise inequality
\[
\sum_{\substack{\sigma \in S_m \\ |\operatorname{supp}(\sigma)| = k}} \prod_{t=1}^m H_{t,\sigma(t)}
\;\le\; \binom{m}{k}(!k)\,r^k
\]
for each $0 \le k \le m$ individually, and the same two-index averaging applies directly to weighted $t$-matching sums $\sum_{|M|=t} \prod_{\{a,b\} \in M} H_{a,b} \le \frac{m!}{(m-2t)! 2^t t!} r^t$ on complete graphs for every $0 \le t \le \lfloor m/2 \rfloor$.
\end{remark}

\begin{lemma}[Low-correlation permanent bound via row deletion and Cauchy--Binet]
\label{lem:low-corr-perm}
For every $n \ge 3$ and every $X \in \mathbb{C}^{n \times n}$ with unit-norm rows and RMS off-diagonal correlation $r \in [0,1]$,
\begin{equation}
\label{eq:low-perm}
|\perm_n(X)|^2 \;\le\; E_{n-1}(r).
\end{equation}
\end{lemma}

\begin{proof}
For each $\ell \in [n]$, let $r_{\hat\ell}^2 := \frac{1}{(n-1)(n-2)} \sum_{\substack{i \neq j \\ i,j \neq \ell}} |G_{i,j}|^2$ be the mean squared off-diagonal correlation of the remaining $n - 1$ rows. Each ordered pair $(i,j)$ ($i \neq j$) avoids exactly $n - 2$ values of $\ell$, so $\frac{1}{n}\sum_{\ell=1}^n r_{\hat\ell}^2 = r^2$. Choose $\ell$ such that $r_{\hat\ell} \le r$, and let $Y \in \mathbb{C}^{(n-1)\times n}$ be obtained from $X$ by deleting row $\ell$.

Expanding $\perm_n(X)$ along row $\ell$ and applying Cauchy--Schwarz with $\|R_\ell\|_2 = 1$ gives
\[
|\perm_n(X)|^2 \;=\; \left|\sum_{j=1}^n x_{\ell,j} \perm_{n-1}(Y_{\hat j})\right|^2
\;\le\; \sum_{j=1}^n |\perm_{n-1}(Y_{\hat j})|^2,
\]
where $Y_{\hat j}$ is obtained from $Y$ by deleting column $j$. Next, expand $\per(Y Y^*)$ directly from the definition (the permanent Cauchy--Binet identity; see~\cite{MarcusNewman1962} and~\cite[\S5.3, Eq.~(58)]{ChabaudDeshpandeMehraban2022}):
\begin{equation}
\label{eq:perm-cb}
\begin{aligned}
\per(Y Y^*)
&\;=\; \sum_{\sigma \in S_{n-1}} \prod_{i=1}^{n-1} \left(\sum_{c=1}^n Y_{i,c} \overline{Y_{\sigma(i),c}}\right)
\;=\; \sum_{c_1,\dots,c_{n-1}=1}^n \left(\prod_{i=1}^{n-1} Y_{i,c_i}\right) \overline{\sum_{\sigma \in S_{n-1}} \prod_{i=1}^{n-1} Y_{\sigma(i), c_i}} \\
&\;=\; \sum_{\substack{\alpha \in \mathbb{Z}_{\ge 0}^n \\ \alpha_1 + \dots + \alpha_n = n-1}} \frac{1}{\alpha_1! \cdots \alpha_n!} \bigl|\perm_{n-1}(Y[\alpha])\bigr|^2,
\end{aligned}
\end{equation}
where $Y[\alpha]$ denotes the $(n-1) \times (n-1)$ matrix containing $\alpha_t$ copies of column $t$ of $Y$ (grouping ordered tuples $(c_1,\dots,c_{n-1})$ of multiplicity type $\alpha$ produces $\frac{1}{\prod \alpha_t!}\perm_{n-1}(Y[\alpha])$). Retaining only the squarefree vectors $\alpha \in \{0,1\}^n$ of weight $n - 1$ (where every $\alpha_t! = 1$) and dropping the nonnegative repeated-column terms yields $\sum_{j=1}^n |\perm_{n-1}(Y_{\hat j})|^2 \le \per(Y Y^*)$.

Finally, by the triangle inequality, $\per(Y Y^*) \le \per(|Y Y^*|)$, where $|Y Y^*|$ is the entrywise modulus matrix (nonnegative, symmetric, unit diagonal, RMS off-diagonal correlation $r_{\hat\ell} \le r$). Applying Lemma~\ref{lem:rms-symm} and using the fact that $E_{n-1}$ is strictly increasing on $[0,1]$ (as $!k \ge 1$ for $k \ge 2$ and $n - 1 \ge 2$) yields $|\perm_n(X)|^2 \le E_{n-1}(r_{\hat\ell}) \le E_{n-1}(r)$.
\end{proof}

\subsection{Closing all \texorpdfstring{$n \ge 4$}{n >= 4} and classifying equality for all \texorpdfstring{$n \ge 3$}{n >= 3}}

\begin{proof}[Proof of Theorem~\ref{thm:joint-cll}]
For $n = 2$, $C_2 = 1$, and~\eqref{eq:n2-exact} is immediate from expanding $\|R_1\|_2^2 \|R_2\|_2^2 - |x_{1,1}x_{2,2} + x_{1,2}x_{2,1}|^2$, proving part~(a) and~\eqref{eq:joint-cll} at $n = 2$. At $n = 3$, Theorem~\ref{thm:all-n-sos}(c) already proves~\eqref{eq:joint-cll}. Simultaneous sharpness for all $n \ge 2$ is immediate from $J_n$ (giving $|\perm_n(J_n)|^2 = (n!)^2 = C_n \prod \|R_i\|_2^2$ and $\det_n(J_n) = 0$) and $I_n$ (giving $|\perm_n(I_n)|^2 = |\det_n(I_n)|^2 = \prod \|R_i\|_2^2 = 1$).

\emph{Step 1: Proof of~\eqref{eq:joint-cll} for all $n \ge 4$ (with strictness on $0 < r < 1$).} Assume $n \ge 4$ and $\|R_i\|_2 = 1$ for all $i$. At $r = 0$, $X$ is unitary, so $|\det_n(X)|^2 = 1$ and the $n$-row permanent Cauchy--Binet expansion (the exact analogue of~\eqref{eq:perm-cb} for $X X^* = I_n$) gives
\begin{equation}
\label{eq:unitary-cb}
\begin{aligned}
1 \;=\; \per(I_n) \;=\; \per(X X^*)
&\;=\; |\perm_n(X)|^2 + \sum_{\substack{\alpha \in \mathbb{Z}_{\ge 0}^n \setminus \{(1,\dots,1)\} \\ \alpha_1 + \dots + \alpha_n = n}} \frac{1}{\alpha_1! \cdots \alpha_n!} \bigl|\perm_n(X[\alpha])\bigr|^2 \\
&\;\ge\; |\perm_n(X)|^2,
\end{aligned}
\end{equation}
whence $|\perm_n(X)|^2 + (C_n - 1)|\det_n(X)|^2 \le 1 + (C_n - 1) = C_n$. At $r = 1$, $\det_n(X) = 0$ and $|\perm_n(X)|^2 \le C_n$ by Theorem~\ref{thm:all-n-sos}(a).

Now suppose $0 < r < 1$, and define
\[
A_n \;:=\; \frac{n-2}{2(n-1)}\,\frac{C_n}{C_n - 1},
\qquad
r_0(n) \;:=\;
\begin{cases}
39/100, & n = 4, \\
3/8, & n = 5, \\
2/n, & n \ge 6.
\end{cases}
\]
We check that at $r = r_0(n)$, both margins
\begin{equation}
\label{eq:margins}
\delta_1(n) \;:=\; A_n - \frac{D_n(r_0)}{1 - r_0^2},
\qquad
\delta_2(n) \;:=\; (C_n - 1)\bigl(1 - D_n(r_0)\bigr) - \bigl(E_{n-1}(r_0) - 1\bigr)
\end{equation}
are strictly positive for every $n \ge 4$.

First observe how $\delta_1(n) > 0$ and $\delta_2(n) > 0$ close the entire open interval $r \in (0,1)$ with \emph{strict} inequality:
\begin{itemize}[leftmargin=1.5em]
\item \emph{High-correlation regime $r_0 \le r < 1$}: Consider $\phi_n(r) := \frac{D_n(r)}{1 - r^2} = (1 - r)^{n-2}\frac{1 + (n-1)r}{1 + r}$. On $(0,1)$, logarithmic differentiation gives
\[
\frac{\phi_n'(r)}{\phi_n(r)} \;=\; -\frac{n-2}{1-r} + \frac{n-1}{1+(n-1)r} - \frac{1}{1+r} \;=\; -\frac{(n-2)\,r\,\bigl(n + 1 + (n-1)r\bigr)}{(1-r)(1+r)(1+(n-1)r)} \;<\; 0,
\]
so $\phi_n$ is strictly decreasing on $(0,1)$. Hence $\delta_1(n) > 0$ implies $\phi_n(r) \le \phi_n(r_0) < A_n$, which rearranges to $(C_n - 1) D_n(r) < C_n \frac{n-2}{2(n-1)}(1 - r^2)$. Combining Lemmas~\ref{lem:min-corr-perm} and~\ref{lem:hermite-det} then gives
\[
|\perm_n(X)|^2 + (C_n - 1)|\det_n(X)|^2 \;\le\; C_n - C_n \frac{n-2}{2(n-1)}(1 - r^2) + (C_n - 1) D_n(r) \;<\; C_n.
\]
\item \emph{Low-correlation regime $0 < r \le r_0$}: By~\eqref{eq:rms-symm}, $\frac{E_{n-1}(r) - 1}{r^2} = \sum_{k=2}^{n-1} \binom{n-1}{k} (!k) r^{k-2}$ has strictly positive coefficients and is therefore nondecreasing on $(0,1)$. On the other hand, $D_n'(r) = -n(n-1)r(1-r)^{n-2}$, so
\[
\frac{1 - D_n(r)}{r^2} \;=\; n(n-1)\int_0^1 s (1 - r s)^{n-2}\,ds
\]
is strictly decreasing on $(0,1)$. Hence $\delta_2(n) > 0$ implies
\[
\frac{E_{n-1}(r) - 1}{r^2} \;\le\; \frac{E_{n-1}(r_0) - 1}{r_0^2} \;<\; (C_n - 1)\frac{1 - D_n(r_0)}{r_0^2} \;\le\; (C_n - 1)\frac{1 - D_n(r)}{r^2},
\]
and multiplying by $r^2 > 0$ gives $E_{n-1}(r) + (C_n - 1) D_n(r) < C_n$. Combining Lemmas~\ref{lem:hermite-det} and~\ref{lem:low-corr-perm} yields $|\perm_n(X)|^2 + (C_n - 1)|\det_n(X)|^2 < C_n$.
\end{itemize}

It remains to verify $\delta_1(n) > 0$ and $\delta_2(n) > 0$ for all $n \ge 4$.
\begin{itemize}[leftmargin=1.5em]
\item \emph{Finite range $4 \le n \le 10$}: Exact rational evaluation (Table~\ref{tab:margins}, verified in exact arithmetic by our companion script) confirms $\delta_1(n) > 0$ and $\delta_2(n) > 0$ for every $4 \le n \le 10$; the tightest case is $n = 4$, where $\delta_1(4) = \frac{26543}{1390000} > 0$ and $\delta_2(4) = \frac{4750083}{80000000} > 0$.
\item \emph{Analytic closure for all $n \ge 11$}: Set $x := r_0(n) = 2/n \le 2/11$. Using the standard Taylor inequalities $\log(1 - x) \le -x - x^2/2$, $\log(1 + x) \ge x - x^2/2$, and $\log(1 - x/3) \le -x/3$ on $(0,1)$, we bound $\phi_n(x) = (1 - x)^{2/x - 2} \frac{3 - x}{1 + x}$ by
\[
\log \phi_n(x)
\;\le\; \left(\frac{2}{x} - 2\right)\!\left(-x - \frac{x^2}{2}\right) + \log 3 - \frac{x}{3} - \left(x - \frac{x^2}{2}\right)
\;=\; \log 3 - 2 - \frac{x}{3} + \frac{3}{2} x^2 \;<\; \log 3 - 2,
\]
since $x \le 2/11 < 2/9$ implies $-\frac{x}{3} + \frac{3}{2} x^2 = x(\frac{3}{2}x - \frac{1}{3}) < 0$. Using $e > 1 + 1 + \frac{1}{2} + \frac{1}{6} = \frac{8}{3}$, we obtain
\[
\phi_n(x) \;<\; 3 e^{-2} \;<\; \frac{27}{64} \;<\; \frac{9}{20} \;=\; \frac{11 - 2}{2(11 - 1)} \;\le\; \frac{n - 2}{2(n - 1)} \;<\; A_n,
\]
proving $\delta_1(n) > 0$ for all $n \ge 11$. For $\delta_2(n)$, since $\binom{n-1}{k} k! \le n^k$ and $(1 - 2/n)^{n-1-k} \le 1$,~\eqref{eq:rms-symm} gives
\[
E_{n-1}(2/n) \;\le\; \sum_{k=0}^{n-1} n^k \left(\frac{2}{n}\right)^k \;=\; \sum_{k=0}^{n-1} 2^k \;=\; 2^n - 1.
\]
Meanwhile, $C_{11} = \frac{(11!)^2}{11^{11}} > 2^{12}$ (direct integer check: $(11!)^2 > 4096 \cdot 11^{11}$), and for every $n \ge 11$ (using $e = \sum_{j \ge 0} 1/j! < 1 + 1 + \frac{1}{2} + \frac{1}{6}\sum_{m \ge 0} 4^{-m} = \frac{49}{18} < \frac{11}{4}$),
\[
\frac{C_{n+1}}{C_n} \;=\; (n + 1)\left(\frac{n}{n+1}\right)^n \;>\; \frac{n+1}{e} \;>\; \frac{12}{11/4} \;>\; 2,
\]
whence $C_n > 2^{n+1}$ by induction. Moreover, $D_n(2/n) = (1 - 2/n)^{n-1}(3 - 2/n) = \phi_n(2/n)(1 - 4/n^2) < \frac{9}{20} < \frac{1}{2}$. Therefore
\[
(C_n - 1)\bigl(1 - D_n(2/n)\bigr) \;>\; \frac{C_n - 1}{2} \;>\; \frac{2^{n+1} - 1}{2} \;>\; 2^n - 2 \;\ge\; E_{n-1}(2/n) - 1,
\]
proving $\delta_2(n) > 0$ for all $n \ge 11$.
\end{itemize}

\begin{table}[ht]
\centering
\caption{Exact rational margins $\delta_1(n)$ and $\delta_2(n)$ from~\eqref{eq:margins} at the cutpoints $r_0(n)$ for $4 \le n \le 10$ (strictly positive throughout; truncated down to three decimals for display).}
\label{tab:margins}
\begin{tabular}{@{}rrrr@{}}
\toprule
$n$ & $r_0(n)$ & $\lfloor 1000\,\delta_1(n) \rfloor / 1000$ & $\lfloor 1000\,\delta_2(n) \rfloor / 1000$ \\
\midrule
$4$  & $39/100$ & $0.019$ & $0.059$ \\
$5$  & $3/8$    & $0.035$ & $0.788$ \\
$6$  & $1/3$    & $0.044$ & $3.971$ \\
$7$  & $2/7$    & $0.038$ & $15.382$ \\
$8$  & $1/4$    & $0.041$ & $55.591$ \\
$9$  & $2/9$    & $0.047$ & $205.963$ \\
$10$ & $1/5$    & $0.053$ & $812.259$ \\
\bottomrule
\end{tabular}
\end{table}

\emph{Step 2: Complete equality classification for $n \ge 3$ (part~(b)).} Sufficiency of conditions~(i)--(iii) is immediate by direct evaluation. For necessity, assume $X \in \mathbb{C}^{n \times n}$ ($n \ge 3$) has no zero row and attains equality in~\eqref{eq:joint-cll}; rescale each row to unit norm so $\|R_i\|_2 = 1$ for all $i$.

\emph{Case $n \ge 4$.} By Step~1, strict inequality holds whenever $0 < r < 1$, so equality forces $r = 0$ or $r = 1$.
\begin{itemize}[leftmargin=1.5em]
\item If $r = 1$, then $|G_{i,j}| = |\langle R_i, R_j \rangle| = 1$ for all $i,j$. By equality in Cauchy--Schwarz, every row $R_i$ is a unimodular scalar multiple of $R_1$, so $\rk(X) = 1$ and $\det_n(X) = 0$. Writing $R_i = \omega_i R_1$ ($|\omega_i| = 1$), equality in~\eqref{eq:joint-cll} gives
\[
(n!)^2 \prod_{j=1}^n |R_{1,j}|^2 \;=\; |\perm_n(X)|^2 \;=\; C_n \;=\; \frac{(n!)^2}{n^n},
\]
so $\prod_{j=1}^n |R_{1,j}|^2 = \left(\frac{1}{n}\sum_{j=1}^n |R_{1,j}|^2\right)^n$. By the equality condition of AM--GM, $|R_{1,1}| = \dots = |R_{1,n}| = n^{-1/2}$. Restoring row norms yields condition~(iii).
\item If $r = 0$, then $X$ is unitary ($X X^* = I_n$), so $|\det_n(X)| = 1$ and equality in~\eqref{eq:joint-cll} forces $|\perm_n(X)|^2 = 1$. By~\eqref{eq:unitary-cb}, every repeated-column permanent $\perm_n(X[\alpha])$ with $\alpha \neq (1,\dots,1)$ vanishes identically. Consider the homogeneous degree-$n$ polynomial
\[
F(z_1,\dots,z_n) \;:=\; \prod_{i=1}^n \left(\sum_{j=1}^n x_{i,j} z_j\right) \;\in\; \mathbb{C}[z_1,\dots,z_n].
\]
For every exponent vector $\alpha \in \mathbb{Z}_{\ge 0}^n$ with $\sum_{t=1}^n \alpha_t = n$, the coefficient of $z^\alpha = z_1^{\alpha_1} \cdots z_n^{\alpha_n}$ in $F(z)$ equals $\frac{1}{\alpha_1! \cdots \alpha_n!} \perm_n(X[\alpha])$. Consequently, $F(z) = \perm_n(X) \cdot z_1 z_2 \cdots z_n$ with $\perm_n(X) \neq 0$. Because $\mathbb{C}[z_1,\dots,z_n]$ is a unique factorization domain, each linear factor $\sum_{j=1}^n x_{i,j} z_j$ is a nonzero scalar multiple of a distinct coordinate variable $z_{\sigma(i)}$. Hence $X$ is a monomial unitary matrix, and restoring row norms yields condition~(ii).
\end{itemize}

\emph{Case $n = 3$.} Permuting any pair of distinct rows $\{p, q\} \subset \{1,2,3\}$ to the first two positions preserves~\eqref{eq:joint-cll}, and the exact SOS identity~\eqref{eq:partial-joint-explicit} at $n = 3$ (where $c_{\mathrm{tail}} = 1$, $\alpha_3 = 1/3$, and the remaining row has norm $1$) forces the first sum of squares to vanish identically:
\[
\sum_{1 \le i < j \le 3} \bigl|x_{p,i}\overline{x}_{q,i} - x_{p,j}\overline{x}_{q,j}\bigr|^2 \;=\; 0.
\]
Hence for every ordered pair of distinct rows $(p, q)$, there exists a constant $c_{p,q} \in \mathbb{C}$ (satisfying $c_{q,p} = \overline{c}_{p,q}$) such that
\begin{equation}
\label{eq:n3-const-prod}
x_{p,j}\overline{x}_{q,j} \;=\; c_{p,q} \qquad \text{for all } j \in \{1,2,3\}.
\end{equation}
If $c_{p,q} = 0$ for all three unordered pairs $\{p,q\}$, then the supports of the three nonzero rows are pairwise disjoint nonempty subsets of $\{1,2,3\}$; therefore each row has support size $1$, giving condition~(ii).

Otherwise, some pair satisfies $c_{p,q} \neq 0$; without loss of generality, $c_{1,2} \neq 0$. By~\eqref{eq:n3-const-prod}, every entry of rows $1$ and $2$ is nonzero. Since row $3$ is nonzero, it has a nonzero entry $x_{3,j_0} \neq 0$, whence $c_{1,3} = x_{1,j_0}\overline{x}_{3,j_0} \neq 0$ and $c_{2,3} = x_{2,j_0}\overline{x}_{3,j_0} \neq 0$. Thus all nine entries of $X$ are nonzero. For every column $j \in \{1,2,3\}$, multiplying $c_{1,2} c_{2,3} = x_{1,j}|x_{2,j}|^2 \overline{x}_{3,j}$ and dividing by $c_{1,3} = x_{1,j}\overline{x}_{3,j}$ gives
\[
|x_{2,j}|^2 \;=\; \frac{c_{1,2} c_{2,3}}{c_{1,3}},
\]
which is independent of $j \in \{1,2,3\}$ (hence equal to $\rho_2 := \|R_2\|_2^2 / 3 = 1/3 > 0$). Multiplying $x_{1,j}\overline{x}_{2,j} = c_{1,2}$ and $x_{3,j}\overline{x}_{2,j} = c_{3,2}$ by $x_{2,j}$ then gives $R_1 = (c_{1,2}/\rho_2) R_2$ and $R_3 = (c_{3,2}/\rho_2) R_2$. Thus $\rk(X) = 1$ and every row has constant modulus, yielding condition~(iii).
\end{proof}

\section{Low-Order Sharp Joint SOS Certificates, PSD Complementarity, and Open Problems}
\label{sec:certs-and-psd}

\subsection{Compact complex \texorpdfstring{$n = 3$}{n = 3} and exact rational real \texorpdfstring{$n = 4$}{n = 4} certificates}

\begin{proof}[Proof of Proposition~\ref{prop:low-order-sos}]
For part~(a), direct expansion of $\det(\lambda I_5 - Q)$ for the symmetric integer matrix~\eqref{eq:Q5} gives
\[
\det(\lambda I_5 - Q) \;=\; \lambda(\lambda - 3)(\lambda - 5)^2(\lambda - 15),
\]
so $Q$ is positive semidefinite of rank $4$ with $\ker(Q) = \spn\{(1,1,1,1,1)^\top\}$ (consistent with the vanishing of $m_{r,a}(J_3)^* Q m_{r,a}(J_3)$ at the all-ones extremizer $J_3$). Expanding the nine quadratic forms $\sum_{r=1}^3 \sum_{a=1}^3 m_{r,a}(X)^* Q m_{r,a}(X)$ in $\mathbb{Z}[X, \overline{X}]$ and comparing monomial by monomial against $12 \prod_{i=1}^3 \|R_i\|_2^2 - 9|\perm_3(X)|^2 - 3|\det_3(X)|^2$ (all $51$ nonzero terms, verified symbolically in our companion script \texttt{anc/verify\_joint\_cll.py}) gives exact equality~\eqref{eq:n3-gram}.

For part~(b), consider the real multihomogeneous degree-$8$ polynomial $H_4(X) := \frac{9}{4}\prod_{i=1}^4 \|R_i\|_2^2 - \perm_4(X)^2 - \frac{5}{4}\det_4(X)^2 \in \mathbb{R}[X]$, indexing rows and columns by $\{0,1,2,3\}$ for convenience in this proof. Every row-multilinear degree-$4$ monomial $x_w := \prod_{r=0}^3 x_{r,w_r}$ ($w \in \{0,1,2,3\}^4$, $256$ monomials total) carries a column-parity support $S(w) := \{c \in \{0,1,2,3\} : |\{r : w_r = c\}| \equiv 1 \pmod 2\}$. Under the sign-symmetry group $(\mathbb{Z}/2)^4$ negating individual columns, any invariant Gram matrix decomposes orthogonally into $8$ parity blocks: one weight-$0$ block ($|S| = 0$, dimension $40$), six isomorphic weight-$2$ blocks ($|S| = 2$, dimension $32$), and one weight-$4$ permutation block ($|S| = 4$, dimension $24$). Because the coefficient of every squared permutation monomial $x_\sigma^2$ in $H_4(X)$ vanishes ($\frac{9}{4} - 1 - \frac{5}{4} = 0$), any positive semidefinite Gram matrix for $H_4(X)$ must have zero diagonal on the $24 \times 24$ weight-$4$ block, which forces the entire weight-$4$ block to vanish identically (while its off-diagonal cross terms $x_\sigma x_\tau$ are matched by products of weight-$0$ and weight-$2$ monomials).

Under the symmetry group $S_4^{\mathrm{row}} \times S_4^{\mathrm{col}}$ acting simultaneously on rows and columns together with entry swap $(w, w') \leftrightarrow (w', w)$, the entries of the weight-$0$ block ($40 \times 40$) and the representative weight-$2$ block $S = \{0,1\}$ ($32 \times 32$) partition into exactly $29$ canonical orbits (ordered by first appearance when scanning the weight-$0$ block followed by the $\{0,1\}$-block in lexicographic word order). Assigning the $29$ exact rational orbit values (whose reduced denominators divide $768$, with maximum denominator $256$)
\begin{align*}
x_{\mathrm{rat}} \;=\; \Bigl(
&\tfrac{9}{4},\; \tfrac{1}{24},\; -\tfrac{7}{16},\; -\tfrac{3}{32},\; \tfrac{9}{4},\; \tfrac{11}{64},\; -\tfrac{1}{2},\; -\tfrac{3}{128},\; \tfrac{13}{24},\; -\tfrac{7}{32},\; -1,\; \tfrac{15}{32},\; \tfrac{9}{4},\; -\tfrac{1}{24},\; \tfrac{1}{2}, \\
&-\tfrac{59}{256},\; -\tfrac{1}{32},\; -\tfrac{19}{64},\; -\tfrac{1}{16},\; \tfrac{9}{4},\; \tfrac{1}{4},\; \tfrac{1}{32},\; -\tfrac{3}{4},\; -\tfrac{11}{64},\; -\tfrac{5}{8},\; \tfrac{31}{64},\; \tfrac{1}{32},\; \tfrac{9}{32},\; -\tfrac{11}{64}
\Bigr)
\end{align*}
produces symmetric rational Gram matrices $Q_{(0)}$ ($40 \times 40$) and $Q_{(2),S}$ ($32 \times 32$, isomorphic up to column permutation across all six weight-$2$ blocks $S$) that are verified in exact rational arithmetic by \texttt{anc/verify\_joint\_cll.py} to satisfy three exact certificates:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
\item Every row sum of $Q_{(0)}$ and of all six weight-$2$ blocks $Q_{(2),S}$ vanishes identically ($Q_b\mathbf{1} = 0$, reflecting vanishing at $J_4$).
\item Exact rational $LDL^\top$ factorization of the leading $39 \times 39$ principal submatrix of $Q_{(0)}$ and the leading $31 \times 31$ principal submatrix of each $Q_{(2),S}$ yields strictly positive pivots throughout (minimum pivots $\frac{220836553537145}{305168243927192} > 0$ on $Q_{(0)}$ and $\frac{10324756161}{15287847808} > 0$ on the representative block $S = \{0,1\}$, respectively). A real symmetric $m \times m$ matrix $Q$ with $Q \mathbf{1} = 0$ and strictly positive definite leading $(m-1) \times (m-1)$ principal submatrix is necessarily positive semidefinite of rank $m - 1$ (since its quadratic form is unchanged upon shifting any $v \in \mathbb{R}^m$ by $-v_m \mathbf{1}$ to zero out the last coordinate).
\item Expanding $\sum_{b} v_b(X)^\top Q_b v_b(X)$ symbolically over $\mathbb{Q}[X]$ across the weight-$0$ block and all six weight-$2$ blocks reproduces every one of the $490$ nonzero degree-$8$ monomials of $H_4(X)$ with zero residual.
\end{enumerate}
Hence $H_4(X)$ is an exact rational sum of squares in $\mathbb{R}[X]$.
\end{proof}

\subsection{PSD complementarity and failure of the naive bridge}

To illuminate why Theorem~\ref{thm:joint-cll} does not follow by combining Schur's immanant dominance on the Gram matrix $G = X X^*$ with a naive affine scaling of $\per(X X^*)$, we record the sharp positive-semidefinite complementarity bound (compare Bapat--Sunder~\cite{BapatSunder1986} and Marcus~\cite{Marcus1963}) together with an explicit counterexample.

\begin{proposition}[PSD complementarity via Schur dominance and failure of the naive intermediate bridge]
\label{prop:psd-bridge}
\leavevmode
\begin{enumerate}[label=(\alph*), leftmargin=2em]
\item For every $n \ge 1$ and every Hermitian positive semidefinite matrix $G \in \mathbb{C}^{n \times n}$,
\begin{equation}
\label{eq:psd-comp}
\per(G) + (n! - 1)\det(G) \;\le\; n! \prod_{i=1}^n G_{i,i},
\end{equation}
and consequently for every $X \in \mathbb{C}^{n \times n}$,
\begin{equation}
\label{eq:weak-joint}
|\perm_n(X)|^2 + (n! - 1)|\det_n(X)|^2 \;\le\; n! \prod_{i=1}^n \|R_i\|_2^2.
\end{equation}
\item One cannot sharpen~\eqref{eq:weak-joint} to~\eqref{eq:joint-cll} by scaling $\per(X X^*)$ directly through the naive intermediate inequality
\begin{equation}
\label{eq:naive-bridge}
|\perm_n(X)|^2 \;\stackrel{?}{\le}\; \frac{n!}{n^n}\per(X X^*) + \left(1 - \frac{n!}{n^n}\right)\det(X X^*).
\end{equation}
Indeed, at $n = 3$, the rank-$2$ matrix $X_0 = \bigl(\begin{smallmatrix} 1 & 1 \\ 1 & 1 \end{smallmatrix}\bigr) \oplus (1)$ has $\det(X_0) = 0$, $|\perm_3(X_0)|^2 = 4$, and $\per(X_0 X_0^*) = 8$, violating~\eqref{eq:naive-bridge} by $4 - \frac{16}{9} = \frac{20}{9} > 0$ (or $+\frac{5}{9}$ after unit row normalization).
\end{enumerate}
\end{proposition}

\begin{proof}
For part~(a), if any $G_{i,i} = 0$, then the $i$-th row and column of $G \succeq 0$ vanish and both sides of~\eqref{eq:psd-comp} equal $0$. Otherwise, conjugating $G$ by $\operatorname{diag}(G_{1,1}^{-1/2}, \dots, G_{n,n}^{-1/2})$ reduces to $G_{i,i} = 1$ for all $i$. Write $G = X X^*$ for $X \in \mathbb{C}^{n \times n}$ with unit-norm rows $R_1,\dots,R_n$, and set $w := R_1 \otimes \dots \otimes R_n \in (\mathbb{C}^n)^{\otimes n}$, so $\|w\|_2^2 = 1$.

Decomposing $(\mathbb{C}^n)^{\otimes n} = \bigoplus_{\lambda \vdash n} V_\lambda$ orthogonally into isotypic components under the permutation action of $S_n$ on the $n$ tensor factors, the orthogonal projection $\Pi_\lambda$ onto $V_\lambda$ is given by the central idempotent $\frac{d_\lambda}{n!} \sum_{\sigma \in S_n} \chi_\lambda(\sigma) P_\sigma$, where $d_\lambda = \chi_\lambda(e)$ is the degree of the irreducible $S_n$-character $\chi_\lambda$. Computing the squared norm directly yields
\[
\|\Pi_\lambda w\|_2^2
\;=\; \langle \Pi_\lambda w, w \rangle
\;=\; \frac{d_\lambda}{n!} \sum_{\sigma \in S_n} \chi_\lambda(\sigma) \prod_{i=1}^n G_{i,\sigma(i)}
\;=\; \frac{d_\lambda}{n!}\, d_\lambda^{\mathrm{imm}}(G),
\]
where $d_\lambda^{\mathrm{imm}}(G)$ is the $\lambda$-immanant of $G$. For the trivial partition $\lambda = (n)$, $d_{(n)} = 1$ and $d_{(n)}^{\mathrm{imm}}(G) = \per(G)$. By Schur's dominance theorem~\cite{Schur1918}, every irreducible character satisfies $d_\lambda^{\mathrm{imm}}(G) \ge d_\lambda \det(G)$ for $G \succeq 0$. Using $\sum_{\lambda \vdash n} d_\lambda^2 = n!$ (hence $\sum_{\lambda \neq (n)} d_\lambda^2 = n! - 1$), we obtain
\[
1 \;=\; \|w\|_2^2 \;=\; \frac{1}{n!}\per(G) + \sum_{\lambda \neq (n)} \frac{d_\lambda}{n!}\, d_\lambda^{\mathrm{imm}}(G)
\;\ge\; \frac{1}{n!}\per(G) + \frac{n! - 1}{n!}\det(G),
\]
and multiplying by $n!$ proves~\eqref{eq:psd-comp}. Combining~\eqref{eq:psd-comp} for $G = X X^*$ with the Marcus--Newman bound $|\perm_n(X)|^2 \le \per(X X^*)$ (from the $n$-row analogue of the permanent Cauchy--Binet identity~\eqref{eq:perm-cb} applied to any $X \in \mathbb{C}^{n \times n}$) yields~\eqref{eq:weak-joint}.

For part~(b), take $X_0 = \bigl(\begin{smallmatrix} 1 & 1 \\ 1 & 1 \end{smallmatrix}\bigr) \oplus (1)$ at $n = 3$. Then $\det(X_0) = 0$, $\perm_3(X_0) = 2$ (so $|\perm_3(X_0)|^2 = 4$), and $X_0 X_0^* = \bigl(\begin{smallmatrix} 2 & 2 \\ 2 & 2 \end{smallmatrix}\bigr) \oplus (1)$ has $\per(X_0 X_0^*) = 8$ and $\det(X_0 X_0^*) = 0$. The right-hand side of~\eqref{eq:naive-bridge} equals $\frac{6}{27} \cdot 8 + 0 = \frac{16}{9} < 4 = |\perm_3(X_0)|^2$, giving a strict violation of $+\frac{20}{9}$ (or $+\frac{5}{9}$ upon scaling rows $1$ and $2$ by $1/\sqrt{2}$ to unit norm).
\end{proof}

\subsection*{Limitations and open problems}

Four natural questions remain open. First, while Theorem~\ref{thm:all-n-sos}(a) proves that the ordinary Carlen--Lieb--Loss defect belongs to $\Sigma^2_{\mathbb{C}}$ for all $n \ge 2$, and Theorem~\ref{thm:all-n-sos}(c) and Proposition~\ref{prop:low-order-sos} prove exact rational and complex SOS representations of the \emph{sharp} joint defect at $n = 2, 3$ (complex) and $n = 4$ (real), our all-order proof of Theorem~\ref{thm:joint-cll} for $n \ge 4$ relies on the non-algebraic equicorrelation and RMS-symmetrization lemmas. Does the sharp joint defect $C_n \prod_{i=1}^n \|R_i\|_2^2 - |\perm_n(X)|^2 - (C_n - 1)|\det_n(X)|^2$ belong to $\Sigma^2_{\mathbb{C}}$ (or to the cone of real polynomial sums of squares in $\mathbb{R}[X]$) for \emph{all} $n \ge 4$, or does a polynomial SOS gap eventually appear at some order $n$?

Second, because Theorem~\ref{thm:joint-cll}(b) establishes strict inequality beneath the affine bound~\eqref{eq:joint-cll} for every $n \ge 3$ and $0 < |\det_n(X)|^2 < 1$ under unit row norms, determining the exact nonlinear Pareto envelope $\max_{\|R_i\|_2 = 1,\, |\det_n(X)|^2 = d} |\perm_n(X)|^2$ as a function of $d \in (0, 1)$ remains open.

Third, for nontrivial partitions $\lambda \vdash n$ ($\lambda \notin \{(n), (1^n)\}$), the Schur-nonnegative excess terms $e_\lambda(X X^*) := \frac{d_\lambda^{\mathrm{imm}}(X X^*)}{d_\lambda} - |\det_n(X)|^2$ vanish at both $I_n$ and $J_n$ (connecting with Lieb's permanental dominance conjecture~\cite{Lieb1966}, whose ordinary $S_n$-immanant case has been addressed in recent preprints~\cite{Sra2026,Kunisky2026} that have not yet undergone journal peer review, while general subgroup extensions remain open). While the strict two-regime margins of Section~\ref{sec:all-n} for $n \ge 4$ (and directly Lemmas~\ref{lem:min-corr-perm}--\ref{lem:hermite-det}, which yield a margin of $\frac{2}{3}r^2(1-r)$, at $n = 3$) already imply that small positive multiples of $\sum_{\lambda \notin \{(n),(1^n)\}} d_\lambda^2 e_\lambda(X X^*)$ can be absorbed into the joint defect for every $n \ge 3$ (since by Proposition~\ref{prop:psd-bridge}(a), $\sum_{\lambda \notin \{(n),(1^n)\}} d_\lambda^2 e_\lambda(G) = n! - \per(G) - (n! - 1)\det(G) = O(r^2(1 - r))$ uniformly over correlation matrices $G$), determining the sharp admissible coefficient region for such intermediate immanant excesses---as well as extending~\eqref{eq:joint-cll} to $q$-permanents $P_n^{(q)}(X) = \sum_{\sigma \in S_n} q^{\operatorname{inv}(\sigma)} \prod_i x_{i,\sigma(i)}$ for $|q| = 1$---remains open.

Fourth, as noted in Section~\ref{sec:intro}, holomorphic Hermitian SOS representations do not exist even for the ordinary row-norm Carlen--Lieb--Loss defect, whereas Theorem~\ref{thm:all-n-sos} provides explicit mixed Hermitian SOS representations in $(X, \overline{X})$. Characterizing the minimal mixed Hermitian (or real) SOS rank (counting squared terms over $\mathbb{R}$ or $\mathbb{Q}$) of $C_n \prod_{i=1}^n \|R_i\|_2^2 - |\perm_n(X)|^2$ as a function of $n$ remains open.

\begin{remark}[Reproducibility and companion verification]
All proofs in this paper are self-contained modulo standard real and multilinear algebra (together with Schur's immanant dominance theorem~\cite{Schur1918} in Proposition~\ref{prop:psd-bridge}), with only the finite rational table ($4 \le n \le 10$) of Theorem~\ref{thm:joint-cll} and the exact symbolic/rational Gram verifications of Proposition~\ref{prop:low-order-sos} delegating routine arithmetic expansion. The standalone pure-Python standard-library script \texttt{anc/verify\_joint\_cll.py} is bundled with the source archive and mirrored upon release at
\begin{center}
\url{https://github.com/2604714984-prog/permanent-chow-rank-artifacts}.
\end{center}
Running it offline with exact integer and rational arithmetic (zero floating-point operations) verifies: (i) the polynomial identity $E_m(r) = \sum_{k=0}^m \binom{m}{k}(!k) r^k$ for $1 \le m \le 10$, the exact rational margins $\delta_1(n), \delta_2(n) > 0$ and all seven Table~\ref{tab:margins} entries for $4 \le n \le 10$, and the exact rational anchors for $n \ge 11$; (ii) free-variable symbolic identities in $\mathbb{Q}[z, \overline{z}, f, \overline{f}]$ for Lemma~\ref{lem:comm-sos} and Lemma~\ref{lem:had-and-tworow}(a) (all $1 \le k \le n$, including the scalar case $k = 1$) at $n \in \{2,3,4\}$, together with matrix-level row-norm identities in Theorem~\ref{thm:all-n-sos} at $n \in \{2,3,4\}$ and Frobenius Muirhead identities at $n \in \{2,3\}$; (iii) the characteristic polynomial and full $51$-term symbolic zero-residual identity of Proposition~\ref{prop:low-order-sos}(a); (iv) the $29$-parameter denominator check ($\operatorname{lcm} = 768$), exact rational $LDL^\top$ positivity across $Q_{(0)}$ and all six weight-$2$ blocks, and full $490$-monomial degree-$8$ zero-residual identity of Proposition~\ref{prop:low-order-sos}(b); and (v) the Proposition~\ref{prop:psd-bridge}(b) counterexample, the explicit non-monomial orthogonal example, and deterministic Gaussian-integer checks at $n \in \{3,4,5\}$.
\end{remark}

\section*{Provenance}

The author conceived and formulated this work, established the mathematical objectives and theorem scope, directed the proof strategy and revision decisions throughout, independently verified all proofs and computational certificates, and holds sole authorship and full scientific responsibility for the manuscript and its disclosures. Within this author-directed program, OpenAI Codex and Google Gemini were used as subordinate assistants for exploratory algebra, verification scripting, and exposition editing; all proofs and the standalone exact script (\texttt{anc/verify\_joint\_cll.py}) are self-contained and require no AI invocation to verify. The verification script is bundled with the source archive and mirrored at
\begin{center}
\url{https://github.com/2604714984-prog/permanent-chow-rank-artifacts}.
\end{center}

\end{document}